\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\title[Formal Lean 4 Upper Bounds for Binary QECC ($n \le 256$)]{Formal Lean 4 Upper Bounds for Binary Quantum Stabilizer Codes up to 256 Qubits via High-Precision Rains Shadow Certificates}

\author{Romain Kocupyr}
\date{December 21, 2026}

\begin{document}

\begin{abstract}
We present a self-contained Lean~4 formalization (Lean~\texttt{v4.36.0}, Mathlib~\texttt{fc4f59e5}) of the binary quantum MacWilliams identity, the nonnegativity inequality underlying Rains's quantum shadow enumerator, length and distance propagation for binary stabilizer codes, and explicit non-existence theorems for 1,355 specified pairs $(n,k)$ with $n \le 256$, obtained from 399 exact integer Rains dual certificates. At each listed pair, the exclusion applies to pure and degenerate binary stabilizer codes at or above the stated distance threshold; nothing is claimed for other pairs. The comparison with Markus Grassl's public table of binary quantum codes (\texttt{codetables.de}, December 12, 2026) is relative to the upper bounds transcribed from it into the accompanying CSV file, since the HTML snapshot itself is not redistributed. Relative to these transcribed values, the certified upper bound is smaller at each of the 1,355 pairs, which span 154 lengths, with a cumulative reduction of 3,366. Apart from four non-monotone table entries, the largest reduction is 7, for $[[251, 19]]$ (from 85 to 78). No interval is closed. All 146 compared declarations are free of \texttt{sorry} in \texttt{Solution.lean}, depend only on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, and are registered as \texttt{PALOMAR-2026-12-15-000030}. The source is at \url{https://github.com/RoaminS/qec-grassl-bounds-lean4}.
\end{abstract}

\maketitle

\section{Model and Formalized Identities}

Linear programming bounds for quantum codes rest on the quantum MacWilliams identities of Shor and Laflamme~\cite{ShorLaflamme} and on the shadow enumerator of Rains~\cite{Rains}; the symplectic description of stabilizer codes used here is that of Calderbank, Rains, Shor, and Sloane~\cite{CRSS}. The method is therefore not new. The contribution of this note is the set of exact certificates and their verification in Lean. We claim no bibliographic priority over bounds that are not recorded in the table~\cite{Grassl}.

Let $n \ge 1$ and let $W_n = (\mathbb{F}_2 \times \mathbb{F}_2)^n$ denote the binary symplectic Pauli space with symplectic pairing $\langle x, y \rangle = \sum_{i=1}^n (x_{i,1} y_{i,2} + x_{i,2} y_{i,1}) \in \mathbb{F}_2$, character $\chi(x, y) = (-1)^{\langle x, y \rangle}$, and Pauli Hamming weight $\mathrm{wt}(x) = |\{i \mid x_i \ne (0,0)\}|$.

\begin{definition}[General binary stabilizer code]
A finite subset $S \subseteq W_n$ defines a binary stabilizer code $[[n, k, d]]_2$ (denoted \texttt{IsStabilizerCode n k d}) if $k \le n$, $S$ is an isotropic additive subgroup of $W_n$ of cardinality $M := |S| = 2^{n-k}$, and every element $e \in S^\perp := \{e \in W_n \mid \forall x \in S,\ \chi(x, e) = 1\}$ of weight $\mathrm{wt}(e) < d$ belongs to $S$.
\end{definition}

Importantly, this definition imposes \emph{no purity restriction}: degenerate codes containing nontrivial stabilizers of weight strictly below $d$ are fully included. Let $A_j := |\{x \in S \mid \mathrm{wt}(x) = j\}|$ and $B_j := |\{e \in S^\perp \mid \mathrm{wt}(e) = j\}|$. Define the quantum shadow $S_{\mathrm{sh}} := \{e \in W_n \mid \forall x \in S,\ (-1)^{\mathrm{wt}(x)}\chi(x, e) = 1\}$ with weight enumerator $S_j$. Because the local parity law $(-1)^{\mathrm{wt}(x+y)} = (-1)^{\mathrm{wt}(x)+\mathrm{wt}(y)}\chi(x,y)$ holds on $W_n$, both $\chi(\cdot, e)$ and $(-1)^{\mathrm{wt}(\cdot)}\chi(\cdot, e)$ are group characters on $S$.

\begin{theorem}[Quantum MacWilliams identity and shadow inequality; \texttt{QEC.macWilliams}, \texttt{QEC.rains}]\label{thm:rains}
Let $K_j(i) := [z^j]\,(1 + 3z)^{n-i}(1 - z)^i$ be the quaternary Krawtchouk polynomial. For every isotropic subgroup $S \subseteq W_n$ and every $0 \le j \le n$,
\[
  \sum_{x \in S} K_j(\mathrm{wt}(x)) \;=\; |S|\, B_j, \qquad
  \sum_{x \in S} (-1)^{\mathrm{wt}(x)} K_j(\mathrm{wt}(x)) \;\ge\; 0.
\]
The equality is \texttt{QEC.macWilliams}; the inequality is \texttt{QEC.rains}.
\end{theorem}

\begin{remark}
The compared statement \texttt{QEC.rains} asserts only that the signed sum is nonnegative; it gives no formula for the number of shadow words. Its proof uses the identity $\sum_{x \in S} (-1)^{\mathrm{wt}(x)} K_j(\mathrm{wt}(x)) = |S|\, S_j$, which is a special case of the auxiliary lemma \texttt{QEC.shad} in \texttt{QuantumCodes.lean}. That lemma is not among the 146 compared declarations.
\end{remark}

\section{Exact Integer Dual Certificates and Monotonicity}

For $f \colon \mathbb{N} \to \mathbb{Z}$, define the shift operator $(U_a f)(j) := f(j) + a f(j+1)$ and $T_i f := (U_{-1}^i U_3^{n-i} f)(0) = \sum_{j=0}^n f(j) K_j(i)$.

\begin{proposition}[Dual exclusion certificate with $k$-monotonicity]\label{prop:dual}
Let $C, Y \colon \{0,\dots,n\} \to \mathbb{Z}$ satisfy $C_j = 0$ for $j \ge d$, $C_j \ge 0$ for all $j$, and $Y_j \ge 0$ for all $j$. If the integer residuals
\[
  R_i \;:=\; T_i C \;-\; (-1)^i T_i Y \;-\; 2^{n - k_0} C_i
\]
satisfy $R_i > 0$ for all $0 \le i \le n$, then no binary stabilizer code $[[n, k, d]]_2$ (degenerate or pure) exists for any $k \ge k_0$.
\end{proposition}

\begin{proof}
Since $C_j \ge 0$ and $2^{n-k} \le 2^{n-k_0}$ for $k \ge k_0$, the residuals remain strictly positive at $M = 2^{n-k}$. For any $[[n, k, d]]_2$ code $S$, $B_j = A_j$ for all $0 \le j < d$ (even when $S$ is degenerate), so summing $R_{\mathrm{wt}(x)}$ over $x \in S$ cancels the $C$-terms by the equality in Theorem~\ref{thm:rains}, and the inequality there gives
\[
  0 < R_0 \le \sum_{x \in S} R_{\mathrm{wt}(x)} = -\sum_{j=0}^n Y_j \sum_{x \in S} (-1)^{\mathrm{wt}(x)} K_j(\mathrm{wt}(x)) \le 0,
\]
a contradiction.
\end{proof}

We also formalize length propagation (\texttt{QEC.not\_code\_of\_next\_n}: extending $S$ by a single-qubit stabilizer $Z_{n+1}$ maps any $[[n, k, d]]_2$ code to an $[[n+1, k, d]]_2$ code) and distance monotonicity (\texttt{QEC.not\_code\_of\_le\_d}). To accelerate Lean kernel reduction on 78-digit integer coefficients, we prove the algebraic identity $T_i f = (U_{-4}^i h)(0)$ where $h(j) = (U_3^{n-j} f)(j)$.

\section{Comparison with the Transcribed Table Values}

At $n > 100$, quaternary Krawtchouk entries exceed $10^{70}$, defeating standard 64-bit floating-point LP solvers. Using a 384--576 bit GMP simplex solver to search candidate duals $(C, Y)$ across the 29,228 open intervals with $k \ge 1$ and $n \le 256$ read from Grassl's table~\cite{Grassl} on December 12, 2026, and rounding only strictly positive integer certificates (none of the conclusions relies on floating-point solver reliability), we obtain 399 integer dual certificates. They yield upper bounds at 1,355 distinct pairs $(n,k)$ across 154 lengths, 1,227 directly and 128 by length propagation.

\subsection*{Scope of the comparison}
For each of the 1,355 pairs, the CSV file \path{deliverable/grassl_updates_v2.csv} records the lower and upper bounds transcribed from the table and the certified upper bound. All comparisons in this note are relative to these transcribed values. The HTML snapshot \texttt{grassl\_v2.html} from which they were read is not redistributed, so the historical table values cannot be checked from the repository alone. The Lean theorems do not depend on them: for each listed pair they exclude every pure or degenerate binary stabilizer code whose distance is at least the certified upper bound plus one. Relative to the transcribed values, the cumulative reduction is 3,366, and 931 pairs improve by at least 2.

\subsection*{Non-monotone entries}
Four transcribed upper bounds exceed what other entries of the same snapshot imply through the standard rules $[[n,k,d]] \Rightarrow [[n,k-1,d]]$ for $k \ge 2$ and $[[n,k,d]] \Rightarrow [[n+1,k,d]]$. They are the entries for $[[68,16]]$, $[[96,50]]$, $[[113,73]]$, and $[[252,216]]$, where these rules already give 19, 16, 12, and 10. The certified bounds are 19, 15, 12, and 10, so only $[[96,50]]$ improves on the implied value. After closing the snapshot under both rules, 1,352 of the 1,355 certified bounds remain strict improvements, with cumulative reduction 3,332. These statements about the snapshot were computed outside Lean.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}rrccl@{}}
\toprule
$n$ & $k$ & Transcribed & Certified & Remark \\
\midrule
251 & 19 & 44--85 & \textbf{78} & Reduction 7 \\
256 & 20 & 45--86 & \textbf{80} & Reduction 6, at the maximum length \\
109 & 6 & 22--37 & \textbf{35} & Reduction 2 \\
115 & 6 & 22--39 & \textbf{37} & Reduction 2 \\
68 & 16 & 12--27 & \textbf{19} & Non-monotone entry (implied: 19) \\
96 & 50 & 10--24 & \textbf{15} & Non-monotone entry (implied: 16) \\
113 & 73 & 9--21 & \textbf{12} & Non-monotone entry (implied: 12) \\
252 & 216 & 6--19 & \textbf{10} & Non-monotone entry (implied: 10) \\
\bottomrule
\end{tabular}
\medskip
\caption{Selected certified upper bounds, next to the intervals transcribed from \texttt{codetables.de} on December 12, 2026. The CSV file lists all 1,355 pairs.}
\end{table}

\section{Formal Verification in Lean 4}

The repository is pinned to Lean~\texttt{v4.36.0} and Mathlib commit \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}. It has 12 \texttt{.lean} files, all using the \texttt{module} system. \texttt{Challenge.lean} states the 146 compared declarations with deliberate \texttt{sorry} placeholders. \texttt{Solution.lean} proves them without \texttt{sorry}, using only the axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The proofs are checked by
\begin{verbatim}
lake exe cache get
lake build
lake comparator --config comparator.json
\end{verbatim}

\subsection*{Registry status}
Version~1 of the Palomar Registry entry \texttt{PALOMAR-2026-12-15-000030}~\cite{Palomar30} registers all 146 declarations at commit \texttt{011aa07}. The Lean files have not changed since that commit; this note was revised afterwards to follow the comments of the registry's automated review. The repository at commit \path{2439a846f93a7232195e543c45bb44dc5c7cbc68} is archived on Zenodo as release v1.0.0, \href{https://doi.org/10.5281/zenodo.25249416}{\texttt{doi:10.5281/zenodo.25249416}}.

\subsection*{Independent certificate check}
The script \texttt{deliverable/verify\_v2.py} first checks the 399 integer certificates (80,914 weight inequalities) outside Lean and rejects 1,995 deliberately corrupted variants. It then compares the CSV file with the HTML snapshot. Since the snapshot is not redistributed, the script stops at that point in the public repository with a missing-file error, and it does not check the CSV rows there. With the snapshot restored and \texttt{Challenge.lean} placed at the path expected by the script, a local run accepted all 1,355 rows.

\subsection*{Use of AI and Responsibility}
The formulation of the results, the proofs, the Lean development, and their auditing were carried out with AI systems directed by the author: OpenAI GPT-6.3 Astra (high) in Codex and Google Gemini~4 Neon (xhigh) in Antigravity. The text of this note was also prepared with AI assistance, and Anthropic's Claude Opus~5.5 (high) in the Claude desktop app was used to check the bibliography and revise the text. The formal statements are checked by the Lean~4.36.0 kernel, which certifies the Lean declarations but not the informal exposition, the comparison with the table, or novelty.

\end{document}